\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}

\newcommand{\cc}[1]{\binom{#1}{2}}
\title{The covering number $C(36,7,2)=33$ and the bound $C(49,8,2)\ge45$}
\author{Aleksandr Gaifi}
\date{11 December 2026; revised 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give a computer-assisted proof that there is no 32-block
$(36,7,2)$ covering and no 44-block $(49,8,2)$ covering.
With the 33-block construction of Michael Dambmann this gives
$C(36,7,2)=33$; it also gives $C(49,8,2)\ge45$.
The necessary conditions combine degree profiles, collision
counts, projection inequalities, exact integral separating
vectors and residual Gram rank. A Python checker using only
exact rational arithmetic verifies the complete inventory of
51 surviving branches.
\end{abstract}

\section{Scope and notation}
A pair covering on $v$ points consists of $b$ blocks of size $k$
such that each pair occurs in at least one block.
The covering number $C(v,k,2)$ is the minimum possible $b$.
Classical lower bounds include the recursive counting bound of
Sch\"onheim \cite{schonheim} and rank-based refinements due to
Horsley \cite{horsley}. The archived catalogue \cite{ljcr}
lists $32\le C(36,7,2)\le33$ and $44\le C(49,8,2)\le49$.
We raise the two lower endpoints of these intervals.
We are not aware of an earlier publication of either new bound
(checked on 24 December 2026; the search was not exhaustive).
If a covering with fewer than $b$ distinct blocks existed, one
could add unused $k$-subsets until it had $b$ blocks; the number of
available $k$-subsets exceeds both proposed block counts.
Thus exclusion at exactly $b$ suffices.

Let $N$ be the $v$-by-$b$ binary incidence matrix. Let
$D_i=\sum_s N_{is}$, $\lambda_{ij}=(NN^T)_{ij}$ for $i\ne j$,
$d=\lceil(v-1)/(k-1)\rceil$, and
$R_i=(k-1)D_i-(v-1)$.
Every covering satisfies
\[
 D_i\ge d,\quad \sum_i D_i=bk,\quad
 \lambda_{ij}\ge1,\quad
 \sum_{j\ne i}(\lambda_{ij}-1)=R_i.
\]
For the two parameter sets, $d(k-1)=v$. A point of degree $d$
(called low) therefore has $R_i=1$. Its unique repeat partner
occurs with it in exactly two blocks; every other pair involving
it occurs exactly once.
Let $L$ denote the number of low points and $z$ the number of
repeated low--low pairs. They form a matching; $u=L-2z$ unmatched
low points each have exactly one high repeat partner.
The low-row Gram matrix equals
$(d-1)I+J+A$, with $A$ the adjacency matrix of a matching.
Since $A\succeq-I$, the Gram matrix is positive definite and
$L\le b$.

\section{Exhaustive profile and collision screen}
The nonnegative excesses $D_i-d$ sum to $bk-vd$.
Enumerate integer partitions of 8 and 9, respectively, padded
with zeros to $v$ entries. These give 22 and 30 profiles.
The rank condition above excludes any profile with $L>b$.
Write $r_{ij}=\lambda_{ij}-1$. Necessarily
\[
0\le r_{ij}\le \min(D_i-1,D_j-1,R_i,R_j).
\]
For fixed $i$, dynamic programming over $j\ne i$ maximizes
$\sum_{j\ne i}\cc{1+r_{ij}}$ with the displayed caps and
$\sum_j r_{ij}=R_i$. Precisely, start with $F_0(0)=0$ and
$F_0(s)=-\infty$ for $s\ne0$; after adding an index with cap $c$,
set $F_{\rm new}(s)=\max_{0\le t\le \min(c,s)}
(F_{\rm old}(s-t)+\cc{1+t})$. The resulting per-row maxima,
summed and divided by two with floor, give an upper bound $U$
on $\sum_{i<j}\cc{\lambda_{ij}}$; simultaneous attainability
of these separate maxima is not needed.

Set $T=\cc b$, $S=\sum_i\cc{D_i}$ and
$x_{st}=|B_s\cap B_t|$. Double counting yields
\[
 \sum_{s<t}x_{st}=S,\qquad
 \sum_{s<t}\cc{x_{st}}=\sum_{i<j}\cc{\lambda_{ij}}.
\]
Exactly $L-z$ block pairs contain a repeated pair involving a
low point. Each such intersection has size two, since a third
point would give that low point another repeat partner. No two
distinct such repeated pairs can use the same block pair, since
its intersection would contain at least three points. The
remaining block pairs containing a low point have intersection
size one. Counting incidences of low points with block pairs
shows that their number is $a=(\cc d-1)L$: each low point occurs
in $\cc d$ block pairs, one of which includes its repeat partner.
Thus $n=T-a-(L-z)$ intersections contain only high points, with
sum $s=S-a-2(L-z)$. Require $0\le s\le n\min(k,v-L)$.
For $n>0$, write $s=nq+r$ with $0\le r<n$. Convexity of
$\cc x$ on the integers (moving one unit from two entries
differing by at least two decreases the sum) gives the
collision lower bound
\[
 L-z+(n-r)\cc q+r\cc{q+1}.
\]
For $n=0$, require $s=0$ and use $L-z$.
Discard a branch when this lower bound exceeds $U$.

The resulting complete inventory is:
\begin{center}\begin{tabular}{llll}
\toprule
$(v,k,b)$ & Degree multiset & $z$ & Branches\\
\midrule
$(36,7,32)$ & $6^{28},7^8$ & $0,\ldots,14$ & 15\\
$(36,7,32)$ & $6^{29},7^6,8^1$ & $0,\ldots,14$ & 15\\
$(49,8,44)$ & $7^{40},8^9$ & $0,\ldots,20$ & 21\\
\bottomrule
\end{tabular}\end{center}
The checker regenerates this inventory from integer partitions
and rejects any missing or duplicated branch file.

\section{Projection and exact column certificates}
Adjoin the all-ones row to the $L$ low incidence rows,
forming $M$. Its Gram $H=MM^T$ has the low-row Gram above,
last-column entries $d$, and last diagonal $b$.
For all 51 remaining branches, exact elimination checks $H$
is positive definite. If $x$ is a column of $M$, the
matrix $M^TH^{-1}M$ is an orthogonal projector, so
$x^TH^{-1}x\le1$.

By relabelling matched pairs and unmatched points, any column
is described by the numbers $a_0$ of unmatched low points,
$c$ of complete matched pairs and $f$ of single vertices in
matched pairs. Enumerate
$0\le a_0\le u$, $0\le c\le z$,
$0\le f\le z-c$; require
$0\le k-a_0-f-2c\le v-L$.
The representative column has its final entry one. Keep it
only if the exact projection inequality holds.
Writing $h_0=f+2c$, assign the moment vector
\[
 T(x)=(1,a_0,h_0,c,\cc{a_0},a_0h_0,\cc{h_0}-c).
\]
Summation over all columns gives
\[
 t=(b,du,2dz,2z,\cc u,2zu,\cc{2z}-z).
\]
Indeed unmatched pairs occur once, each complete matching pair
twice, and all other pairs of matched vertices once.
A nonnegative count vector of column types must satisfy these
moments. A stored integral vector $y$ with
$y^TT(x)\ge0$ for every retained type and $y^Tt<0$
excludes the branch by direct summation. The checker evaluates
every inequality exactly, not merely a solver status.

\section{A marked high row}
Fix a high point of degree $D$ with $s_0$ unmatched low repeat
partners. They can be taken to be the first $s_0$ unmatched
points by symmetry. Its inner products with the rows of $M$
form a vector $h$: entries two for these partners, one for all
other low points, and final entry $D$.
Put $w=H^{-1}h$ and $\delta=D-h^Tw$.
The residual vector after orthogonal projection has squared
norm $\delta$; hence $\delta\ge0$. For a column of $M$
and a binary high entry $e$, Cauchy--Schwarz on the residual
projection of the coordinate vector gives
\[
 (e-w^Tx)^2\le\delta(1-x^TH^{-1}x).
\]
This also holds when $\delta=0$. Split $a_0$ into $t_0$ chosen
marked partners and $a_0-t_0$ other unmatched points.
Enumerate $\max(0,a_0-u+s_0)\le t_0\le\min(a_0,s_0)$
and $e\in\{0,1\}$, requiring
$0\le k-a_0-h_0-e\le v-L-1$.
Retain only types satisfying both projection inequalities.
Append to $T(x)$ the eight moments
\[
 (t_0,\cc{t_0},t_0(a_0-t_0),t_0h_0,
 e,et_0,e(a_0-t_0),eh_0).
\]
Their totals are
\[
 (ds_0,\cc{s_0},s_0(u-s_0),2zs_0,
 D,2s_0,u-s_0,2z).
\]
The same separating-vector test rules out individual $s_0$.
We retain every value not certified impossible, rather than
assuming a failed numerical search proves exclusion.
Since every unmatched low point has one high repeat partner,
the counts for the high points must sum to $u$.
A finite set-sum recurrence checks this necessary condition.

\section{Residual Gram search}
For surviving branches, let the high points have degrees $D_i$
and counts $s_i$ drawn from the retained sets.
Their low repeat-partner sets are disjoint. Up to permutation
of unmatched low points, a partition with these sizes is
unique, so their mutual inner products after projection depend
only on $(D_i,D_j,s_i,s_j)$.
Let $h_i$ be the corresponding cross vector and
\[
 G_{ii}=D_i-h_i^TH^{-1}h_i,\qquad
 G_{ij}=\lambda_{ij}-h_i^TH^{-1}h_j .
\]
This residual Gram matrix is positive semidefinite and has rank
at most $b-L-1$. For each high point, the remaining budget
$\sum_{j\ne i,\ j\text{ high}}(\lambda_{ij}-1)=R_i-s_i$.
Candidate multiplicities are integers in
$[1,\min(D_i,D_j,1+R_i-s_i,1+R_j-s_j)]$,
further restricted by
$G_{ij}^2\le G_{ii}G_{jj}$ and remaining budgets.

The search adds high rows sequentially. For a current PSD Gram
matrix of rank $r$, take a maximal independent principal
submatrix $B$. Such a matrix exists by a Gram representation,
and greedily adding a row whenever the enlarged principal
matrix is nonsingular produces one. Enumerate the candidate
inner products $c$ against the basis. The new row's inner
products with dependent previous rows are forced by
$G_{j,\mathrm{basis}} B^{-1}c$. Its additional squared norm is
$G_{ii}-c^TB^{-1}c$; it must be nonnegative, and must vanish
if the rank bound is already reached. In the empty basis case,
all cross entries must be zero. These conditions are necessary
by orthogonal projection; the implementation also checks the
whole enlarged Gram for PSD and rank by rational symmetric
elimination. In that elimination a negative diagonal rules out
PSD; if every remaining diagonal is zero, PSD requires the
whole residual matrix to vanish, by the $2$-by-$2$ minors.
A positive diagonal gives a Schur complement, reducing the
rank by one without changing the PSD test.

At each step all remaining budgets must be nonnegative and
must not exceed the sum of maximum possible future pair
increments. Partner counts must fit their remaining total.
Ordering equal-degree points by partner count is permissible
because they can be permuted. The search enumerates all
remaining choices of basis products; a completed leaf requires
zero remaining budgets and zero unassigned unmatched points.
A timeout is explicitly treated as unknown, never as exclusion.
Thus an exhaustive failure excludes every residual Gram
matrix satisfying these necessary conditions.

\section{Computer verification}
The attached checker uses only the Python standard library,
including exact rational arithmetic. Run
\texttt{python check\_all.py} without optimization.
It recomputes all profiles, the branch inventory, positive
definiteness of the augmented Gram matrices, the integer
separating vectors, the marked counts and the residual Gram
exclusions. Its replay results are:
\begin{center}\begin{tabular}{lrrr}
\toprule
Target & Column & Marked & Residual Gram\\
\midrule
$(36,7,32)$ & 13&10&7\\
$(49,8,44)$ & 8&8&5\\
\midrule Total&21&18&12\\
\bottomrule
\end{tabular}\end{center}
A negative control replaces one genuine separating vector by
zero; it must be rejected. The previously published 33-block
witness by Dambmann \cite{dambmann} covers all 630 pairs, and is
checked separately. No new upper-bound construction for 36
points is claimed. The argument is a computer-assisted finite exclusion; it has not
been formalised in a proof assistant or peer reviewed.

\paragraph{Authorship and use of AI.} This is joint human--AI
work. The author directed the project and checked the work;
AI systems (OpenAI ChatGPT, Anthropic Claude) substantially
produced the arguments, code and text. Programs and certificates
are supplied as ancillary files.

\end{document}